\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,xcolor,needspace}
\usepackage[hmargin=1.04in,top=0.94in,bottom=1in]{geometry}
\definecolor{ink}{HTML}{164E62}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={High-temperature uniqueness under bond resampling and pure-state freezing in power-law spin glasses},
pdfauthor={Yan Ru Pei},pdfkeywords={Spin glasses, long-range interactions, pure states, Gibbs measures, site dilution, heavy tails}}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\1}{\mathbf 1}
\newcommand{\Z}{\mathbb Z}

\newcommand{\cT}{\mathcal T}
\newcommand{\cF}{\mathcal F}
\newcommand{\free}{\mathrm{fr}}
\newcommand{\tv}{\mathrm{TV}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{artanh}
\DeclareMathOperator{\Var}{Var}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\allowdisplaybreaks[1]
\title{\bfseries High-temperature uniqueness under bond resampling\\
and pure-state freezing in power-law spin glasses}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{\small January 2027\quad\href{https://doi.org/10.5281/zenodo.25875558}{\nolinkurl{https://doi.org/10.5281/zenodo.25875558}}}
\begin{document}
\maketitle

\begin{abstract}
Consider the zero-field Ising spin glass on \(\Z^d\) with bonds
\(|x-y|^{-s}X_{xy}\), where \(d/2<s<d\) and the multipliers are centered,
nonconstant and i.i.d.\ with finite \(d/s\) moment. We study random Gibbs
measures whose joint law with the disorder is preserved by resampling
finitely many bonds and reweighting the spins accordingly. At high
temperature this law is unique and selects a pure spin-flip invariant
state. At low temperature, for every stationary law in this class, almost
every pure component has a spatial mean squared local magnetization at
least \(1-K(\log\beta)^{-1/4}\), where \(\beta\) is the inverse temperature.
Two replicas from that component have overlap converging almost surely
to the same spatial mean. Both conclusions allow independent stationary
ergodic site dilution of positive density. We work with distance-ordered
local fields, for which the moment condition is necessary. A forest
estimate controls the effect of distant boundaries at high temperature.
At low temperature we use a finite-volume overlap bound with arbitrary
independent spin weights and show how to apply it to a restriction of the
pure-state decomposition.
\end{abstract}

\section{Two temperature regimes}\label{sec:results}

The overlap of two copies of a finite spin glass can be large even when
spin-flip symmetry forces every one-spin mean to vanish. In infinite
volume we can separate the pure states and ask how much of each spin is
predictable within a single state. We answer this question for a class
of random Gibbs measures specified by their response to local changes of
the disorder.

\paragraph{Model.}
Fix an integer \(d\ge1\). Write \(S\subseteq\Z^d\) for the occupied sites.
The spins are \(\pm1\) there and zero elsewhere. On the unordered pairs
of distinct lattice sites take i.i.d.\ real multipliers \(X_{xy}\),
independent of \(S\). Use Euclidean distance and set
\begin{equation}\label{eq:model}
 J_{xy}=|x-y|^{-s}X_{xy},\qquad
 \frac d2<s<d,\qquad p=\frac ds,\qquad
 \E X=0,\qquad 0<\E|X|^p<\infty .
\end{equation}
Here \(X\) denotes a generic multiplier. Only pairs in \(S\) interact.
We allow a deterministic \(S\). In the stationary results its law is
stationary and ergodic under lattice translations, with
\(\rho=\Prob(0\in S)>0\). This includes the full lattice. The occupation
indicators can be dependent.

Write \(C_L=[-L,L]^d\cap\Z^d\), \(W_L=S\cap C_L\) and \(n_L=|W_L|\).
The free law \(\mu_V\) on a finite \(V\subset S\) has weight
\[
 \exp\!\left(\beta\sum_{\{x,y\}\subset V}J_{xy}\sigma_x\sigma_y\right),
 \qquad 0<\beta<\infty .
\]
We use counting measure and write \(\mu(f)=\int f\,d\mu\).
When a law on the whole lattice is needed, extend \(\mu_V\) by independent
fair spins on \(S\setminus V\).

\paragraph{The infinite-volume convention.}
At each \(x\in S\) sum the field \(\sum_{y\in S\setminus\{x\}}J_{xy}\sigma_y\)
in increasing distance from \(x\), breaking ties lexicographically by the
displacement \(y-x\). Call a configuration good if all these series converge.
A Gibbs measure gives full mass to good configurations and satisfies the
Dobrushin--Lanford--Ruelle (DLR) equations. For finite \(D\subset S\), given
the exterior \(\sigma\), the conditional weights on \(t\in\{-1,1\}^D\) are
\begin{equation}\label{eq:dlr}
 \exp\!\left\{\beta\left(
 \sum_{\{x,y\}\subset D}J_{xy}t_xt_y+
 \sum_{x\in D} t_x \sum_{y\in S\setminus D}J_{xy}\sigma_y
 \right)\right\}.
\end{equation}
A pure state is an extreme point among these Gibbs measures at the fixed
environment \((S,X)\). The spin tail is
\(\cT=\bigcap_{L\ge1}\cF_{C_L^c}\), where \(\cF_U\) is generated by the spins
in \(U\). Conditioning a Gibbs measure \(\Gamma\) on \(\cT\) gives its
decomposition into pure states, as we verify in Lemma~\ref{lem:tail}.

\paragraph{Resampling bonds.}
A selection is a joint law of \((S,X,\Gamma)\) with the prescribed
environment marginal, where \(\Gamma\) is a random Gibbs measure.
For a finite list \(F\) of pairs, replace \((X_e)_{e\in F}\) by fresh
independent copies, leaving the other multipliers fixed. Put
\(g_e(\sigma)=\sigma_x\sigma_y\) for \(e=\{x,y\}\). With primes denoting the
new couplings, change \(\Gamma\) by the normalized tilt
\begin{equation}\label{eq:update}
 \Gamma'(d\sigma)=\frac{U(\sigma)}{\Gamma(U)}\,\Gamma(d\sigma),
 \qquad U(\sigma)=\exp\!\left(\beta\sum_{e\in F}(J'_e-J_e)g_e(\sigma)\right).
\end{equation}
A selection is \emph{resampling-covariant} if the new triple has the same
law, conditionally on \(S\), for each such list. The definition applies
also to atomic disorder, including fair signs. A stationary selection
is invariant in law under simultaneous lattice translations of all three
coordinates.

Equivalently, let \(T_F\) denote normalized tilting by
\(\exp(\beta\sum_{e\in F}J_e g_e)\). Delete \(F\) by putting
\(\Gamma^F=T_F^{-1}\Gamma\). The condition is
\begin{equation}\label{eq:cov}
 (\Gamma^F,X_{F^c})\ \text{is independent of }X_F\text{ given }S .
\end{equation}
Indeed this pair stays fixed in \eqref{eq:update}, and the fresh variables
are independent of it. Conversely, under \eqref{eq:cov} we can restore the
bonds by \(T_F\) with the original or fresh values with the same result
in law. Finite changes preserve goodness and transform the conditional
weights by precisely \eqref{eq:update}.

For the use of joint laws of disorder and Gibbs states see Aizenman and Wehr~\cite[Proposition~5.1 and Appendix~I]{AW}. The condition above uses Read's independent resampling and tilt kernel for product
disorder~\cite[\S IV.A, pp.~18--19, (4.2)--(4.3)]{Read}. We use the
update condition also without assuming translation invariance.

\paragraph{The results.}
Each almost-sure assertion is for each fixed inverse temperature and each
indicated joint law separately. Write \(\E\) for expectation over the
random variables outside a displayed spin average. We say that measures
converge locally in \(L^2\) if their expectations of every cylinder
function converge in \(L^2\).

\begin{theorem}[Existence and high-temperature uniqueness]\label{th:hot}
For each \(\beta\) there is a resampling-covariant selection with
\(\Gamma\) spin-flip invariant almost surely. When the sites have a
stationary law one can take the selection stationary.

There is a \(\beta_{\rm h}>0\), depending only on \(d,s\) and the multiplier
law, such that for \(0<\beta\le\beta_{\rm h}\) the resampling-covariant
selection is unique. Given the environment, \(\Gamma\) is almost surely
the free limit \(\Gamma^{\free}\), which is pure and spin-flip invariant.
For any deterministic \(S\) the free laws converge to it locally in
\(L^2\) of the disorder along every deterministic sequence of finite sets
eventually containing each finite subset of \(S\). Moreover,
\begin{equation}\label{eq:chi}
 \sup_{x\in S}\sum_{y\in S}\E\,\Gamma^{\free}(\sigma_x\sigma_y)^2\le K .
\end{equation}
The bound is uniform in the occupied set and holds also in finite free
volumes. For independent random \(S\) these conclusions hold conditionally
on \(S\).
\end{theorem}

Fr\"ohlich and Zegarlinski~\cite[Theorems~1--2, pp.~126--127]{FZ}
proved high-temperature weak uniqueness in \(L^2\) for independent
boundary conditions and a bound on the spin-glass susceptibility under
stronger moment assumptions. Zegarlinski~\cite[condition (C) and
Proposition~1, p.~915]{Zeg} also obtained weak uniqueness and extremality
at high temperature. Here we control prediction from the boundary
as well as changes of the boundary law. Removing all bonds incident to a
finite set will let us apply the comparison to an infinite-volume
selection satisfying \eqref{eq:cov}.

\begin{theorem}[Freezing in pure states]\label{th:cold}
Suppose the site law is stationary ergodic of density \(\rho>0\).
There are \(K<\infty\) and \(\beta_{\rm l}>1\), depending only on
\(d,s,\rho\) and the multiplier law, such that for each
\(\beta\ge\beta_{\rm l}\) the following holds for every stationary
resampling-covariant selection. Almost surely the tail decomposition of
\(\Gamma\) gives full mass to pure states \(\nu\) for which
\begin{equation}\label{eq:q}
 q(\nu)=\lim_{L\to\infty}\frac1{n_L}\sum_{x\in W_L}\nu(\sigma_x)^2
 \ \ge\ b_\beta:=1-K(\log\beta)^{-1/4}>0 .
\end{equation}
For almost every such component, two independent replicas drawn from
that same \(\nu\) satisfy
\begin{equation}\label{eq:samerep}
 \lim_{L\to\infty}\frac1{n_L}\sum_{x\in W_L}\sigma_x\tau_x=q(\nu)
 \qquad \nu\otimes\nu\text{-almost surely}.
\end{equation}
In particular a spin-flip invariant \(\Gamma\) is almost surely
nonextremal. Almost every environment admits a pure state satisfying
\eqref{eq:q} and its distinct spin reversal.
\end{theorem}

Chan~\cite[Theorem~5 and \S9.4]{chan} treats distance-ordered Gibbs
states and asymmetric subsequential limits in one dimension under a
finite variance hypothesis. Theorem~\ref{th:cold} gives a quantitative
conclusion for typical components of every stationary selection in the
specified class, in all dimensions under \eqref{eq:model}.

\begin{theorem}[Symmetric disorder]\label{th:gauge}
If \(X\) is symmetric, at every \(\beta\) each resampling-covariant
selection is invariant in law under finite site gauges. These multiply
the spins by signs \(\epsilon_x\) equal to \(1\) off a finite set and
replace \(X_{xy}\) by \(\epsilon_x\epsilon_yX_{xy}\), pushing the spin
law forward by the spin change. Given \(S\) alone, the averaged spin
law is fair product on \(S\). On \(\{n_L\to\infty\}\), almost surely
for almost every pure component in the tail decomposition,
\[
 \lim_{L\to\infty}\frac1{n_L}\sum_{x\in W_L}\sigma_x=0
 \quad \nu\text{-almost surely},\qquad
 \lim_{L\to\infty}\frac1{n_L}\sum_{x\in W_L}\nu(\sigma_x)=0 .
\]
No spatial stationarity is required.
\end{theorem}

Thus for fair signs or standard Gaussian multipliers the large squared
means in \eqref{eq:q} coexist with zero spatial magnetization.
Uniqueness in Theorem~\ref{th:hot} concerns the specified joint laws.
The results separate two temperature regimes and leave open the behavior
between them. They give neither a sharp transition nor a count of
pure-state pairs. The overlap in \eqref{eq:samerep} does not compare
distinct components or establish replica symmetry breaking.

\paragraph{Two estimates.}
In the positive-density setting the sum of absolute incident couplings
diverges at each occupied site. Even the construction of Gibbs measures
therefore requires control of cancellations. Section~\ref{sec:fields}
does this under the joint law of disorder and spins. If the \(p\)-moment
is infinite, almost surely no spin configuration has convergent termwise
fields.

At high temperature we bound the effect of a boundary by exploring from
the spins being tested. Each newly discovered vertex costs a constant
times
\[
 |\E\tanh(\beta J_e)|+\E\tanh^2(\beta J_e).
\]
Centering makes the sum of these costs small. The argument in
Section~\ref{sec:forest} requires independence of the effective boundary
weight from the bonds still to be explored. Section~\ref{sec:delete}
obtains this independence for any resampling-covariant selection by
removing infinitely many bonds in total variation.

At low temperature we use the finite-volume overlap estimate of
Pei~\cite[Theorem~1 and the site-dilution paragraph]{sets}. It applies
with an arbitrary joint spin weight independent of the bonds in the
tested window. Related finite-volume results include those of
Chan~\cite[Theorems~3 and~4, \S8]{chan} on segments and cycles and
Okuyama and Ohzeki~\cite[Theorem~1]{oo} for Gaussian interactions in
arbitrary dimension. The independent-weight formulation lets us test a
window inside an infinite system. In Section~\ref{sec:cold} we first
bound the average squared prediction of a spin from the tail. The key
to \eqref{eq:q} is that this bound still applies after restricting the
tail decomposition to components with small \(q\), if they have positive
mass.

Sections~\ref{sec:point} and~\ref{sec:pressure} give quantitative
consequences. At finite variance the mean squared correlation is
asymptotic to \(\beta^2 |x-y|^{-2s}\E X^2\) uniformly over distinct sites and
the free volume as \(\beta\downarrow0\). We give two-sided bounds also for
symmetric disorder of infinite variance. For stationary ergodic sites of positive density, the free pressure per lattice site has a deterministic
\(L^1\) limit at all temperatures and a continuous derivative near
\(\beta=0\).

\section{Distance-ordered fields and Gibbs measures}\label{sec:fields}

The good set is Borel and invariant under finite spin changes. Splitting
off finitely many summands in the fields and conditioning in a finite
set proves consistency of \eqref{eq:dlr} there. We may define the kernels
on the complement by independent fair resampling inside the given set,
leaving vacancies fixed. This convention preserves consistency, since
finite spin changes also preserve the complement. We always require
full mass on the good set.

\begin{proposition}[The field moment]\label{prop:moment}
For stationary ergodic sites of positive density and nonconstant i.i.d.\
multipliers, almost surely \(\sum_{y\in S\setminus\{x\}}|J_{xy}|=\infty\)
at every occupied site. If \(\E|X|^p=\infty\), almost surely at every such
site infinitely many terms have modulus greater than one, for every spin
configuration. These statements require no centering.
\end{proposition}

\begin{proof}
By the pointwise ergodic theorem in cubes, almost surely at every occupied
\(x\) the count \(N_x(r)\) of other occupied sites at distance less than
\(r\) is at least \(c r^d\) for all sufficiently large \(r\). Condition on
such a site set. Choose \(a>0\) with \(\Prob(|X|>a)>0\). The series of
means of \(|x-y|^{-s}\1_{\{|X_{xy}|>a\}}\) diverges by the count and
\(s<d\), whereas the centered series converges by independence and
\(2s>d\). This proves the first claim. For the second,
\[
 \sum_{y\in S\setminus\{x\}}\Prob(|X|>|x-y|^s)
 =\E N_x(|X|^{1/s})=\infty .
\]
Use independence and the second Borel--Cantelli lemma. Countably many
sites suffice, and the magnitudes are independent of the spin choices.
\end{proof}

\subsection{A uniform estimate for partial sums}

We return to \eqref{eq:model}. Read~\cite[\S III.C.4, (3.68)--(3.69)]{Read22}
considers a decomposition into independent parts controlled in \(L^1\)
and \(L^2\). Here the large and small parts of a bond come from truncating
the same variable and can be dependent. We need a bound on the bias of
the small part as well as its second moment. All sums over distances in
the proof count displacement
vectors with their multiplicities. Letters \(c,C,K\) in estimates may
change from line to line.

\begin{lemma}\label{lem:sums}
For \(a\ge0\),
\begin{equation}\label{eq:shell}
 \sum_{z\in\Z^d\setminus\{0\}}\min\{a^2|z|^{-2s},a|z|^{-s}\}\le C_{d,s} a^p .
\end{equation}
Put \(U_e=J_e\1_{\{|J_e|\le1\}}\). At each lattice site \(x\),
\begin{equation}\label{eq:three}
 \sum_{e\ni x}\left(\Prob(|J_e|>1)+|\E U_e|+\E U_e^2\right)<\infty .
\end{equation}
\end{lemma}

\begin{proof}
For \(a>0\) split at \(R=a^{1/s}\). Dyadic shells give
\(a\sum_{0<|z|<R}|z|^{-s}\le C a R^{d-s}\) and
\(a^2\sum_{|z|\ge\max(1,R)}|z|^{-2s}\le C a^2\max(1,R)^{d-2s}\).
Both are at most \(C a^p\). Centering gives
\(|\E U_e|\le\E[|J_e|\1_{\{|J_e|>1\}}]\), which also bounds the
large-bond probability. Apply \eqref{eq:shell} at \(a=|X|\) and average.
\end{proof}

Fix \(x\) and enumerate the other lattice sites in field order. Let
\(P_m,B_m,V_m\) be the sums of the three respective terms in
\eqref{eq:three} after index \(m\), on the full lattice. All tend to zero.
The next estimate controls the maximum in the joint law of spins and
bonds. Compare Chan's maximal field estimate in one dimension
\cite[\S9.4]{chan}. Truncation allows us to work throughout at moment \(p\).

\begin{lemma}[Field tails]\label{lem:fields}
Fix a finite free volume and its occupied sites, independently of the
bonds. Write \(y_j\) for the \(j\)-th neighbor in the enumeration and
omit absent terms in the sums. For \(B_m\le\varepsilon/2\) and \(n>m\),
\begin{equation}\label{eq:max}
 \E\mu_V\left(
 \max_{m<k\le n}\left|\sum_{j=m+1}^{k}J_{xy_j}\sigma_{y_j}\right|
 >\varepsilon\right)
 \le P_m+\frac{2\sqrt{V_m}}{\varepsilon}
       \exp\!\left(2\beta B_m+C_\beta V_m\right).
\end{equation}
Any fixed sublist may also be omitted from the tested sum.
\end{lemma}

\begin{proof}
Let \(I\) be the edges in the tested segment. Replace \(J_e\) there by
\(U_e\), recomputing the spin law. Both the law and the event are unchanged
unless a truncation occurs, at cost at most \(P_m\). Delete \(I\) altogether
to obtain a spin law \(\mu_0\) independent of the bonds on \(I\).
Condition on the other bonds. The truncated law has density relative to
\(\mu_0\) given by
\begin{equation}\label{eq:density}
 R=\frac{\exp(\beta\sum_{e\in I}U_e g_e)}
          {\mu_0(\exp(\beta\sum_{e\in I}U_e g_e))}
 \le \exp\!\left(\beta\sum_{e\in I}U_e(g_e-\mu_0(g_e))\right)
\end{equation}
by Jensen's inequality. For \(|t|\le4\beta,\ |u|\le1\) we have
\(e^{tu}\le1+tu+C_\beta u^2\). Fixing the spins and integrating the
independent variables on \(I\) therefore gives
\begin{equation}\label{eq:second}
 \E_I\mu_0(R^2)\le
 \exp\!\left(\sum_{e\in I}(4\beta|\E U_e|+C_\beta\E U_e^2)\right).
\end{equation}
This estimate holds for any underlying spin law independent of \(I\).

Under the product of \(\mu_0\) and the bond law on \(I\), condition on
the spins. The absolute drift of every partial sum is at most \(B_m\)
and the total variance at most \(V_m\). Kolmogorov's maximal inequality
bounds the event with truncated couplings by \(4V_m/\varepsilon^2\).
Cauchy--Schwarz with \eqref{eq:second} gives \eqref{eq:max}.
\end{proof}

\subsection{Joint limits of free laws}

\begin{proposition}\label{prop:compact}
Let \(V_N\subset S\) be finite sets chosen independently of the
multipliers given \(S\), containing the occupied part of each fixed
finite lattice set with probability tending to one. Every subsequential
weak limit of \((S,X,\mu_{V_N})\) is a resampling-covariant selection
with spin-flip invariant \(\Gamma\). Such limits exist. If \(S\) is
stationary, \(V_N=S\cap(a_N+C_N)\) with \(a_N\) uniform in \(C_N\)
independent of \(S,X\) gives stationary limits.
\end{proposition}

\begin{proof}
The environment law is fixed on a countable product of Polish spaces.
The probabilities on \(\{-1,0,1\}^{\Z^d}\) form a compact metrizable
space in the weak topology. Tightness gives joint limits. A limit
\(\Gamma\) has the required site support and flip invariance by cylinder
identities. The joint convergence still holds when we include one
configuration sampled from each random measure. Indeed, integrating a
spin cylinder function against the measure gives a continuous function
of that measure.

For fixed \(m,n,x\) the strict exceedance in \eqref{eq:max}, with \(x\)
occupied and the indicated segment of all occupied neighbors, is an
open event in the joint variables. The probability of missing any
relevant site tends to zero. Portmanteau transfers \eqref{eq:max} to
the limiting sample. Let \(n\to\infty\). If two sums after \(m\)
differ by more than \(2\varepsilon\), at least one differs from the sum
at \(m\) by more than \(\varepsilon\). Thus the probability of such an
oscillation tends to zero with \(m\). Applying the Cauchy criterion at
rational tolerances and all occupied sites proves goodness almost surely.

To check \eqref{eq:dlr}, fix a finite lattice set \(A\) and take
\(D=A\cap S\). Write \(k_D f\) for the kernel applied to a spin cylinder
function \(f\), retaining the exterior spins. We must pass the identity
\begin{equation}\label{eq:test}
 \E\left[H(S,X,\Gamma)\,\Gamma\big(u(f-k_D f)\big)\right]=0
\end{equation}
for bounded continuous \(H\) and an exterior cylinder \(u\) on \(A^c\).
It suffices to take unit bounds on the tests. In finite volume the
identity holds with the finite-volume kernel on the event \(D\subseteq
V_N\), at a cost \(o(1)\) on its complement. Truncate each exterior
field in that kernel to the first \(m\) neighbors. By \eqref{eq:max},
omitting the internal sites, except on an event of probability tending
uniformly to zero with \(m\), each exponent changes by at most
\(\beta |A|\varepsilon\). The normalized expectation then changes by
at most \(\exp(2\beta |A|\varepsilon)-1\).

For fixed \(m\) all the sites used by the truncated kernel lie in the
volume if occupied, up to probability \(o(1)\). The resulting tests are
bounded and continuous. Take the weak limit, then \(m\to\infty\), using
goodness in the limit, and finally \(\varepsilon\downarrow0\).
This proves \eqref{eq:test}. Disintegrating against \(H\) gives the DLR
identities for almost every \((S,X,\Gamma)\), since only countably many
cylinder indicators and finite lattice sets are needed.

For each finite \(F\), the resampling identity holds in finite volume
whenever all the occupied endpoints are present. Its failure on the
remaining event costs \(o(1)\) for bounded tests. The tilt in
\eqref{eq:update} is continuous in the finitely many old and new bond
values and in the spin measure for weak convergence. Include independent
fresh variables and pass the identity to the limit, also testing against
functions of \(S\). This proves the conditional update rule.

For the stated uniform translations, each fixed set lies inside the
translated cube with probability tending to one. Translating the center
distribution by any fixed vector changes it by \(o(1)\) in total
variation. Stationarity of the environment and translation covariance
of the finite construction give stationarity of every limit.
\end{proof}

\subsection{Pure states for the conditional specification}

\begin{lemma}\label{lem:tail}
For any Gibbs measure \(\Gamma\) the conditional spin laws \(\nu_\sigma\)
given \(\cT\) can be chosen measurably in the environment and sample.
They are almost surely pure Gibbs measures. Purity and tail triviality
are equivalent. Under a stationary selection the joint law including
\(\sigma\) and \(\nu_\sigma\) is stationary.
\end{lemma}

\begin{proof}
Let \(k_r\) be the kernel for \(W_r\). At fixed environment, for every
cylinder indicator \(f\), \(k_r f\) is a conditional expectation given
\(\cF_{C_r^c}\) under \(\Gamma\). By reverse martingale convergence its
limit is \(\Gamma[f\mid\cT]\), simultaneously for the countably many
indicators. The limiting consistent cylinder probabilities define
\(\nu_\sigma\), using an arbitrary fixed fallback on failure of these
conditions. This construction is Borel, and at fixed environment it is
tail measurable. A monotone class argument extends the conditional
expectation property to bounded measurable spin functions. In particular
\(\nu_\sigma\) is supported on good configurations almost surely.
Multiplying each conditional identity for \(\Gamma\) by a tail indicator
preserves it. Disintegration and the countable cylinder tests then show
that almost every \(\nu_\sigma\) satisfies all the Gibbs equations.

For a cylinder indicator \(f\), using \(\nu_\sigma(k_r f)=\nu_\sigma(f)\)
almost surely, we have
\[
 \int \Gamma(d\sigma)\,\nu_\sigma\big[(k_r f-\nu_\sigma(f))^2\big]
 =\Gamma\big[(k_r f)^2\big]-\int\Gamma(d\sigma)\,\nu_\sigma(f)^2
 \longrightarrow 0 .
\]
The integrand decreases with \(r\) almost surely, since it is the variance
of a conditional expectation on decreasing exterior fields under the
component. Hence for almost every \(\sigma\) it tends to zero for all
cylinder indicators. Density gives tail triviality of \(\nu_\sigma\).

In any nontrivial binary convex decomposition of a tail-trivial Gibbs
law, both Gibbs summands have bounded densities relative to that law.
Integrating \(k_r f\) in either summand gives its expectation of \(f\).
Under the original law \(k_r f\) converges in \(L^2\) to the constant
expectation of \(f\), forcing agreement on all cylinders. Conversely,
conditioning on a tail event of intermediate probability and on its
complement splits a Gibbs law into two distinct Gibbs laws.

Finally, translated cubes give cofinal exhaustions with the same tail
field. Their limits agree almost surely by the conditional expectation
property, simultaneously for the countably many translates and tests.
The field order respects translations, so the joint construction preserves
stationarity.
\end{proof}

\section{Prediction from a boundary and comparison of volumes}\label{sec:forest}

We first work on a finite simple graph with independent real bonds,
using the same Ising weight. No moment assumption is needed here.
Write
\[
 t_e=\tanh(\beta J_e),\qquad
 w_e=|\E t_e|+\E t_e^2,\qquad
 \lambda=\max_x\sum_{e\ni x}w_e .
\]
Let \(A,B\) be disjoint vertex sets with \(A\ne\varnothing\). A forest
rooted at \(A\) has one vertex of \(A\) per component, includes every
root, and has no other isolated vertices. Direct the edges away from
the roots. We write \(F:A\to B\) when such a forest meets \(B\).
Write \(|F|\) for its number of edges.

Use a nonnegative, nonzero joint weight on the spins in \(B\). Absorb
all interactions internal to \(B\) into this weight. The resulting
\emph{effective} weight must be independent of the whole collection
of remaining bonds. In a comparison this independence must hold for
the pair of effective weights jointly. Each system can omit any
deterministically specified edges meeting \(B\). We may also include
a fixed nonnegative, nonzero weight on \(A\), common in the comparison.
All remaining spins have counting measure.

\begin{proposition}[Boundary estimate]\label{prop:forest}
Let \(f\) be a spin monomial supported on \(A\). For the Gibbs law
\(\mu\) just described, and a second such law \(\widetilde\mu\) using the
same bonds in the comparison, there is a universal \(C\) such that
\begin{equation}\label{eq:forest}
 \max\left\{
 \E\Var_\mu\!\big(\mu[f\mid\cF_B]\big),\
 \E|\mu(f)-\widetilde\mu(f)|^2
 \right\}
 \le 4\sum_{F:A\to B}\prod_{e\in F} C w_e .
\end{equation}
The sum can be taken on the graph with the internal edges of \(B\)
removed.
\end{proposition}

\begin{proof}
We use second-order cancellation and a tree expansion as in the
high-temperature work of Fr\"ohlich and Zegarlinski
\cite[Proposition~2.4]{FZ}. The Taylor expansion of a squared difference
at a deleted edge follows Zegarlinski~\cite[pp.~916--921,
(17)--(28) and (36)--(43)]{Zeg}. In particular the three tests in
\eqref{eq:der} occur in \cite[(24)]{Zeg}. We extend the calculation to
the boundary prediction variance and retain an edge in a separate
estimate when its realized strength is large.
Condition throughout on the effective boundary weights.

\paragraph{A single edge.}
Start with discovered set \(D=A\). Before hitting \(B\) allow an arbitrary
common weight on \(D\) and any monomial \(f\) there. Choose an edge
\(e=ij\) to a fresh vertex, \(i\in D,\ j\notin D\), and fix all remaining
bonds except this one. Write \(t=t_e,\ g=\sigma_i\sigma_j\), let
\(\mu_0\) be the law with \(e\) deleted, and put \(c=\mu_0(g)\).
Restoring the edge multiplies the probability by \((1+tg)/(1+tc)\).
Use the corresponding deleted quantities for the second law, and set
\(t=0\) in a system omitting the edge.

Write \(H_f(t)\) for either quantity on the left of \eqref{eq:forest}
before averaging the bonds. If \(j\notin B\), we claim
\begin{equation}\label{eq:der}
 |H'_f(0)|+\sup_{|t|\le1/2}|H''_f(t)|
 \le C_0\big(H_f(0)+H_g(0)+H_{fg}(0)\big).
\end{equation}
For comparison, put \(u=(\mu_0(f),\mu_0(g),\mu_0(fg))\) and define
\[
 a_t(u)=\frac{u_f+t u_{fg}}{1+t u_g}.
\]
Then \(H_f(t)=(a_t(u)-a_t(\widetilde u))^2\). For \(|t|\le1/2\)
the function \(a_t\) and its first two \(t\)-derivatives have uniformly
bounded gradients in \(u\in[-1,1]^3\), since the denominator is at
least \(1/2\). Each difference is bounded by a constant times
\(\|u-\widetilde u\|\). Differentiating the square proves \eqref{eq:der}.

For prediction let \(z,z'\) be independent boundary configurations
drawn under \(\mu_0\). Use the vector \(u\) of the three deleted
conditional means given \(z\), and \(u'\) given \(z'\). The restored
conditional mean is \(a_t(u)\) and the relative boundary probability is
\(b_t(u)=(1+t u_g)/(1+tc)\). Consequently
\[
 H_f(t)=\tfrac12\E_{z,z'}\left[
 (a_t(u)-a_t(u'))^2 b_t(u)b_t(u')\right].
\]
The \(b_t\) factors and their first two derivatives are uniformly
bounded. The same gradient bounds give a constant times
\(\E_{z,z'}\|u-u'\|^2\), which is twice the sum of the three deleted
prediction variances. This proves \eqref{eq:der}. When \(j\in B\)
a constant suffices on the right by bounded derivatives, including
when just one system uses the edge.

\paragraph{Averaging the edge.}
Use Taylor's formula on \(|t|\le1/2\), together with
\[
 |\E[t\1_{\{|t|\le1/2\}}]|\le|\E t|+2\E t^2,\qquad
 \Prob(|t|>1/2)\le4\E t^2 .
\]
The constant term contributes at most \(H_f(0)\). This branch deletes
\(e\), keeps \(D\) fixed and continues with \(f\). The derivative terms
give the three deleted tests in \eqref{eq:der} on \(D\cup\{j\}\), with
total coefficient at most \(C w_e\). On \(|t|>1/2\) retain the realized
interaction in the common weight on \(D\cup\{j\}\), with the old test.
This adds at most \(4w_e\) to the total coefficient for discovering \(j\).
For a discovery in \(B\) terminate the branch with the trivial bound
four, increasing \(C\) to cover the constant derivative bound.

All the tests on a new discovered set are from a fixed finite list.
The retained weight on the large-edge branch depends only on the old
weight and the sampled edge. Thus we may first average the remaining
bonds and then bound the discovery branches by their total coefficient
times a uniform bound over fixed tests and weights on the enlarged
set. This order keeps the future disorder independent.

\paragraph{Histories.}
At each stage sample any still unprocessed edges internal to \(D\) and
absorb them in its weight. Take the first remaining edge out of \(D\) in
a fixed ordering. If there is none and \(D\) misses \(B\), factorization
makes both discrepancies zero. In every contributing history the
discovery edges form a rooted forest stopped at its first hit of \(B\).
Given this forest the history of deletions and discoveries is determined,
since at each step the edge is discovered precisely when it belongs to
the forest. The uniform bound at a discovery has already accounted for
all test and weight choices. Iterating on the finite graph therefore gives
the right side of \eqref{eq:forest}, enlarged to all forests meeting
\(B\).
\end{proof}

\paragraph{Why independence is imposed after absorption.}
Take \(A=\{x\}\) and put every other vertex in \(B\). For \(1\le i\le m\)
use edges \(x\ell_i\) with \(t_{x\ell_i}=s_i/m\), and disjoint edges
\(u_i v_i\) with \(t_{u_i v_i}=h\eta_i\), where \(m\ge2\), \(0<h<1\)
is fixed and the signs \(s_i,\eta_i\) are independent and fair.
Include an isolated vertex with spin \(z\). Write vertex names also
for their spins. Before absorbing the internal edges impose the constraints
\[
 v_i=1,\qquad \ell_i=z(s_i\eta_i)u_i .
\]
This weight alone is independent of the entire vector \((s_i)\). But
summing \(u_i\) under the constraints gives a factor proportional to
\(1+xzh/m\) for each \(i\). Thus
\[
 \mu[x\mid z]=z\tanh\!\left(m\atanh(h/m)\right).
\]
With \(z\) free its law is unbiased. Prediction from \(B\) has variance
at least \(\tanh^2(m\atanh(h/m))\). Pinning \(z=1\) in the second system
gives the same squared difference of means. The two pre-absorption
weights together are independent of \((s_i)\), yet all rooted trees use
only star edges, with total bound at most
\(4((1+C/m^2)^m-1)=O(m^{-1})\). The effective weights fail the required
independence.

\subsection{Summability and the free state}

Order the roots, and order children by a fixed vertex order. With
\(k=|A|\), there are at most \(4^{m+k}\) ordered shapes with \(m\) edges.
Indeed, adjoining one parent of the \(k\) roots gives a rooted ordered
tree encoded by a parenthesis word of length \(2(m+k)\). For each
shape drop injectivity in the sum over locations. Summing leaves first
bounds the sum of the products of \(w_e\) by \(\lambda^m\).
Thus \eqref{eq:forest} is summable for \(4C\lambda<1\), also on a fixed
countable graph with \(\lambda\) defined by a supremum. In particular,
for fixed \(A\) the sum for forests hitting the exterior of an increasing
finite core tends to zero. Every individual forest eventually lies
inside, and the full majorant is summable. Summing over singleton targets
\(B=\{y\}\) outside \(A\) costs at most an additional factor \(m\).

For the model \eqref{eq:model}, centering and
\[
 |\tanh u-u|+\tanh^2u\le C_1\min\{u^2,|u|\}
\]
give \(w_{xy}\le C_1 G_\beta(|x-y|)\), where for \(r>0\)
\begin{equation}\label{eq:GH}
 G_\beta(r)=\E\min\{(\beta r^{-s}X)^2,\beta r^{-s}|X|\},\qquad
 H_\beta(r)=\E\min\{(\beta r^{-s}X)^2,1\}.
\end{equation}
Applying \eqref{eq:shell} with \(a=\beta|X|\) yields
\begin{equation}\label{eq:lambda}
 \lambda\le C_1\sum_{z\ne0} G_\beta(|z|)
 \le C_2 \beta^p\E|X|^p .
\end{equation}
Choose \(\beta_{\rm h}\) so that even the majorant
\(C_1G_{\beta_{\rm h}}\) has row sum at most \(1/(8C)\).
It dominates the weights for the whole interval \([0,\beta_{\rm h}]\)
and every occupied set.

\begin{proposition}[Free convergence and purity]\label{prop:free}
For \(0\le\beta\le\beta_{\rm h}\) the free laws have the convergence,
purity and susceptibility properties in Theorem~\ref{th:hot}. Local
\(L^2\) comparison with the free limit is uniform in this interval and
extends to the boundary weights and omissions of
Proposition~\ref{prop:forest} outside an exhausting core.
\end{proposition}

\begin{proof}
Fix \(S\). For two free volumes containing a finite core \(D\supseteq A\),
take their union and put the vertices outside \(D\) in \(B\).
Absent vertices can be added as independent spins, omitting their
incident edges. The effective weights use only internal boundary disorder.
For a monomial on \(A\), \eqref{eq:forest} now controls the squared
\(L^2\) difference by the summable majorant for reaching \(S\setminus D\).
The same bound applies to any admitted comparison on a graph retaining
all pairs inside \(D\). This proves the Cauchy assertion and agreement
of all exhaustions, since monomials span the cylinder functions.
Along a subsequence the countably many cylinder probabilities converge
almost surely and consistently. They define the random law
\(\Gamma^{\free}\). Convergence in probability of the measures on
the common disorder space implies joint weak convergence with the
environment. Proposition~\ref{prop:compact} gives a flip-invariant
resampling-covariant Gibbs selection. The argument also works with
random sites by conditioning on them and taking finite cubes for a
measurable construction. Independently uniformly translated cubes have
the same local limit, since they contain each fixed core with probability
tending to one.

For free spins and distinct \(x,y\), flip symmetry gives
\(\mu_V[\sigma_x\mid\sigma_y]=\sigma_y\mu_V(\sigma_x\sigma_y)\).
The prediction variance equals the squared two-point function.
The singleton sum above and the diagonal term one prove \eqref{eq:chi}
uniformly in finite volumes. Pass to the limit first on finite partial
sums.

Finally, fix a monomial \(f\) on \(A\) and a finite
\(B'\subset S\setminus D\). The variance of prediction from \(B'\) is
continuous in the joint marginal. Indeed its second-moment term is
\[
 \sum_z \frac{\mu(f\1_{\{\sigma_{B'}=z\}})^2}
                   {\mu(\sigma_{B'}=z)} ,
\]
where a zero denominator gives a zero term, and each summand is
bounded by its denominator. Pass \eqref{eq:forest} to the limit with
the majorant for reaching \(S\setminus D\). Increase \(B'\) to the
whole exterior and use martingale convergence. Then increase \(D\)
to \(S\) and use reverse martingale convergence. The mean variance
of predicting \(f\) from the tail is zero. Almost surely this holds
simultaneously for all monomials, so the tail is trivial.
Lemma~\ref{lem:tail} proves purity.
\end{proof}

\section{Removing infinitely many incident bonds}\label{sec:delete}

A finite core interacts with infinitely many exterior spins. Conditioning
on those spins can introduce dependence on the very bonds we want to
average. Instead we remove the incident interactions from the spin
measure and then restore only finitely many. The estimate
\eqref{eq:second} controls both operations.

Condition on \(S\). For finite \(D\subset S\) list the occupied pairs
meeting \(D\), internal ones first and then crossing pairs in increasing
length. Resolve ties first by the inner endpoint and then by displacement
so that each site's exterior list has the prescribed field order.
Let \(F_m\) be the first \(m\) pairs, using the entire list if shorter.
Write \(\|\mu-\nu\|_{\tv}=\sup_E|\mu(E)-\nu(E)|\) for total variation
distance.

\begin{lemma}[Deletion and restoration]\label{lem:delete}
For any resampling-covariant selection at any fixed \(\beta\), the
measures \(\Gamma_m=\Gamma^{F_m}\) converge in expected total variation
to a random law \(\Gamma_*\). The pair consisting of \(\Gamma_*\) and
all untouched multipliers is independent of the whole list of incident
multipliers, conditionally on \(S\). Under \(\Gamma_*\) the spins of \(D\)
are fair product and independent of the exterior. Moreover,
\begin{equation}\label{eq:restore}
 \lim_{\ell\to\infty}\E\|T_{F_\ell}\Gamma_*-\Gamma\|_{\tv}=0 .
\end{equation}
\end{lemma}

\begin{proof}
For any finite sublist \(I\) past \(\ell\), take a random spin law
\(\xi\) independent of the multipliers in \(I\). Replacing these
couplings by \(U_e\) in the tilt costs at most the sum of their
large-bond probabilities. The truncated density \(R\) satisfies
\eqref{eq:second} with \(\xi\) in place of \(\mu_0\). Since \(\xi(R)=1\),
Cauchy--Schwarz gives
\begin{align}
 \E\|T_I\xi-\xi\|_{\tv}
 &\le \sum_{e\in I}\Prob(|J_e|>1)
   +\frac12\left[
    \exp\!\left(\sum_{e\in I}(4\beta|\E U_e|+C_\beta\E U_e^2)\right)-1
           \right]^{1/2} \notag\\
 &\le \varepsilon_\ell,\qquad \varepsilon_\ell\longrightarrow0 .
 \label{eq:tv}
\end{align}
The last bound uses \eqref{eq:three} summed over the finite core, with
all entries past \(\ell\) included.

For \(m\ge\ell\), \(\Gamma_\ell=T_{F_m\setminus F_\ell}\Gamma_m\)
and \(\Gamma_m\) is independent of the removed bonds by \eqref{eq:cov}.
Hence \eqref{eq:tv} gives a Cauchy sequence in expected total variation.
The distance is measurable, since the supremum may be taken over the
countable cylinder algebra by approximation under the sum of the two
measures. Take a subsequence with summable expected successive
distances. Almost surely it converges in total variation to a probability
measure by completeness, and the mean Cauchy bound gives convergence in
mean along the whole sequence. The limit is measurable by cylinder
evaluations. For every finite prefix the pair of \(\Gamma_m\) and all
untouched multipliers is independent of that prefix for \(m\) sufficiently
large. Passing to the limit and then increasing the prefix proves the
joint independence asserted for \(\Gamma_*\).

For fixed \(\ell\), \(T_{F_\ell}\) is continuous in total variation
for the sampled finite couplings, by boundedness and strict positivity
of its tilt on finitely many spin assignments. Thus
\[
 \E\|T_{F_\ell}\Gamma_*-\Gamma\|_{\tv}
 =\lim_{m\to\infty}\E\|T_{F_\ell}\Gamma_m-T_{F_m}\Gamma_m\|_{\tv}
 \le \varepsilon_\ell .
\]
For the inequality use \eqref{eq:tv} on \(F_m\setminus F_\ell\) with
\(\xi=T_{F_\ell}\Gamma_m\), independent of that sublist by
\eqref{eq:cov} and independence of the multipliers. This proves
\eqref{eq:restore} without any uniform continuity assumption for a
growing tilt.

It remains to identify the law on \(D\). Every \(\Gamma_m\) is equivalent
to \(\Gamma\), so gives full mass to the original good set. Along the
almost surely convergent subsequence the same holds for \(\Gamma_*\),
even though that set depends on the environment. The conditional
kernel on \(D\) under \(\Gamma_m\) is \eqref{eq:dlr} with the first
\(m\) interactions deleted. All internal terms eventually disappear,
and for each good configuration the remaining fields tend to zero
by the chosen order. The kernel thus converges to fair product.
In its conditional identities against exterior cylinders, replace
\(\Gamma_m\) by \(\Gamma_*\) along the subsequence at a cost bounded
by a constant times total variation. Bounded convergence under
\(\Gamma_*\) proves the asserted independence and fairness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hot}]
Existence follows from Proposition~\ref{prop:compact}. At high temperature
Proposition~\ref{prop:free} gives all the stated properties of the free
selection. To prove uniqueness, fix any resampling-covariant selection,
condition on \(S\) and take a monomial \(f\) on \(A\subseteq D\).
Use Lemma~\ref{lem:delete} with \(\ell\) large enough to include every
pair inside \(D\). The \(D\)-marginal of \(T_{F_\ell}\Gamma_*\) is a
finite Gibbs calculation on \(D\) and the exterior endpoints \(B\)
touched by the prefix. Indeed the base measure on \(D\cup B\) is fair
product on \(D\) times the joint marginal of \(\Gamma_*\) on \(B\).
That marginal is independent of all the restored bonds. There are
no further interactions to absorb inside \(B\).

Omit the crossing edges in a second system. Its marginal on \(D\)
is the free law \(\mu_D\). Proposition~\ref{prop:forest} bounds
\(\E|(T_{F_\ell}\Gamma_*)(f)-\mu_D(f)|^2\) by the majorant for reaching
\(S\setminus D\), uniformly in \(\ell\). By \eqref{eq:restore} and
boundedness the same estimate holds with \(\Gamma\) in place of
\(T_{F_\ell}\Gamma_*\). Exhaust \(S\) by \(D\). The majorant tends to
zero and \(\mu_D(f)\to\Gamma^{\free}(f)\) in \(L^2\). Agreement almost
surely on all monomials gives \(\Gamma=\Gamma^{\free}\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:gauge}]
Fix one occupied site \(x\) and apply Lemma~\ref{lem:delete} to
\(D=\{x\}\). Under the joint law we can reverse the whole incident
list of occupied couplings while keeping \(\Gamma_*\) and the other
multipliers fixed, by symmetry and joint independence. The spin flip at
\(x\) preserves \(\Gamma_*\). After restoring a finite prefix, reversing
the signs of these couplings therefore pushes the restored measure
forward by the flip. Pass to \(\Gamma\) by \eqref{eq:restore}, testing
against bounded functions of the environment and cylinder evaluations
of the random measure, including products of evaluations. Multipliers
on pairs with a vacant end can also be reversed, since \eqref{eq:cov}
makes every finite list of them independent of the measure and remaining
multipliers. This covers vacant \(x\) as well. Composing the single-site
operations proves invariance under each finite gauge.

After averaging all randomness except \(S\), the spin distribution
is invariant under every finite sign change. Hence it is fair product
on occupied sites. On \(n_L\to\infty\) the strong law, conditional on
\(S\) with sites enumerated in increasing cubes, gives zero spatial
spin mean almost surely. Disintegrate first over the selection and then
over the tail to obtain the almost-sure statement in the sampled
component. Bounded convergence gives the assertion for its one-spin means.
\end{proof}

\section{From a finite window to typical pure states}\label{sec:cold}

Assume throughout this section that the site law is stationary ergodic
of density \(\rho>0\). Put \(v_L=|C_L|\). Then \(n_L/v_L\to\rho\)
almost surely. All averages with denominator \(n_L\) are taken as zero
when \(n_L=0\).

\subsection{An independent weight in a fixed window}

We use the following consequence of Pei~\cite[Theorem~1 and the
site-dilution paragraph in \S1]{sets}. Let \(V\) consist of \(n\) sites
in a lattice cube of side length \(M\), with \(n\ge(\rho/2)M^d\).
Multiply the finite Gibbs weight on \(V\) by any nonzero nonnegative
joint weight on the spins independent of all bonds internal to \(V\).
For the resulting law \(\mu\), uniformly over these choices and for all
sufficiently large \(\beta\),
\begin{equation}\label{eq:prior}
 \E\left[\frac1{n^2}\sum_{x,y\in V}\mu(\sigma_x\sigma_y)^2\right]
 \ge 1-K\big(n^{-1/2}+(\log\beta)^{-1/4}\big).
\end{equation}
Indeed, the exponent parameter of that theorem is \(\alpha=2s\) and
its deterministic coefficients here are exactly \(r^{-s}\). The
diameter, ball and covering bounds hold uniformly at this density.
For the required disorder mixture, condition on a bounded interval
containing two separated bounded intervals of positive mass. This
gives a component with bounded support and positive variance.
The overlap identity follows by expanding the square for two independent
draws from \(\mu\) at the same weight and bonds. The estimate itself
needs no moment assumption on the multipliers.

For any resampling-covariant selection and each fixed \(L\), take
\(F\) to be all occupied internal pairs of \(W_L\). Given \(S\), the
\(W_L\)-marginal of \(\Gamma^F\) is a random spin weight independent of
the bonds in \(F\) by \eqref{eq:cov}. Restoring the internal bonds
gives exactly the \(W_L\)-marginal of \(\Gamma\), since the tilt uses
only those spins. Thus \eqref{eq:prior} applies to this marginal whenever
\(n_L\ge\rho v_L/2\). In particular, no exterior configuration sampled
from the interacting law is held fixed in this application. Multiply
by \(n_L^2/v_L^2\), average over the sites and take \(L\to\infty\).
Bounded convergence and the density limit give
\begin{equation}\label{eq:win}
 \liminf_{L\to\infty}\E\left[
 \frac1{v_L^2}\sum_{x,y\in W_L}\Gamma(\sigma_x\sigma_y)^2\right]
 \ge \rho^2 b_\beta .
\end{equation}
Here \(b_\beta\) is from \eqref{eq:q} with the constant of
\eqref{eq:prior}. Take \(\beta_{\rm l}\) large enough that \(b_\beta>0\).
For a selection obtained by Proposition~\ref{prop:compact}, the outside
volume has already gone to infinity before the window size increases.

The separate finite-volume comparison follows directly as well. If
\(\sigma,\tau\) are independent draws at fixed bonds from \(\mu_{W_L}\),
let
\[
 Q_L=\E\left[\mu_{W_L}^{\otimes 2}
 \left(\left(\frac1{n_L}\sum_{x\in W_L}\sigma_x\tau_x\right)^2\right)\right].
\]
For \(0<\beta\le\beta_{\rm h}\), \eqref{eq:chi} bounds the conditional
expectation given \(S\) by \(K/n_L\) on \(n_L>0\), so \(Q_L\to0\).
At \(\beta\ge\beta_{\rm l}\), \eqref{eq:prior} with constant weight
gives \(\liminf_L Q_L\ge b_\beta\).

\subsection{Prediction from the spin tail}

\begin{proposition}\label{prop:predict}
For every stationary resampling-covariant selection at
\(\beta\ge\beta_{\rm l}\),
\begin{equation}\label{eq:tail}
 \E\,\Gamma\!\left(\Gamma[\sigma_0\mid\cT]^2\right)\ge\rho b_\beta .
\end{equation}
\end{proposition}

\begin{proof}
At fixed environment and \(\Gamma\), let
\(h_{x,r}=\Gamma[\sigma_x\mid\cF_{(x+C_r)^c}]\) and
\(h_x=\Gamma[\sigma_x\mid\cT]\), both zero at vacancies.
For \(y\notin x+C_r\) Cauchy--Schwarz gives
\[
 \Gamma(\sigma_x\sigma_y)^2
 =\Gamma(h_{x,r}\sigma_y)^2\le\Gamma(h_{x,r}^2).
\]
There are at most \(v_r\) exceptions per row. The random quantity
inside the expectation in \eqref{eq:win} is bounded above by
\[
 \frac{v_r}{v_L}
 +\frac{n_L}{v_L}\frac1{v_L}
       \sum_{x\in C_L}\Gamma(h_{x,r}^2).
\]
At fixed \(r\) replace \(n_L/v_L\) by \(\rho\) with vanishing \(L^1\)
error. The expectation of the last spatial average is
\(\E\Gamma(h_{0,r}^2)\) by stationarity. Take \(L\to\infty\) first
in \eqref{eq:win}, then \(r\to\infty\) by reverse martingale convergence
in \(L^2\) and bounded convergence. This gives
\(\rho^2 b_\beta\le\rho\,\E\Gamma(h_0^2)\), as required.
\end{proof}

\subsection{Restricting the component distribution}

Draw \(\sigma\) from \(\Gamma\) and write \(\nu=\nu_\sigma\) for its
tail conditional law. By Lemma~\ref{lem:tail} the enlarged joint law is
stationary. The pointwise ergodic theorem gives almost sure convergence
of \(v_L^{-1}\sum_{x\in C_L}\nu(\sigma_x)^2\), without any ergodicity
assumption on the selection. Dividing by the limiting density gives
existence of \(q(\nu)\) in \eqref{eq:q}. Taking expectations yields
\begin{equation}\label{eq:meanq}
 \rho\,\E q(\nu)=\E\,\nu(\sigma_0)^2
 =\E\,\Gamma(h_0^2)\ge \rho b_\beta .
\end{equation}
An average alone could conceal a positive mass of components with small
\(q\). We show that the same inequality would apply to a selection
supported on just those components.

For invariance of overlaps under local changes see Newman and
Stein~\cite[Lemma~4.1 and the subsequent remark on spin overlap]{NS}.
For the self-overlap here it suffices to control the change of each
distant one-spin mean.

\begin{lemma}\label{lem:tiltq}
For a pure Gibbs measure \(\nu\), the existence and value of \(q(\nu)\)
are unchanged by a finite bond tilt.
\end{lemma}

\begin{proof}
Write \(W\) for the tilt normalized by \(\nu(W)=1\). For \(x\notin C_R\),
\[
 |\nu(W\sigma_x)-\nu(\sigma_x)|
 \le \nu\!\left(\left|\nu[W\mid\cF_{C_R^c}]-1\right|\right).
\]
By tail triviality and reverse martingale convergence this tends to
zero as \(R\to\infty\), uniformly in \(x\) outside the cube.
The difference of squared means is bounded by twice this expression.
For fixed \(R\) the fraction of sites in \(C_R\) vanishes as \(L\to\infty\).
This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:cold}]
At each environment and spin law let \(D\) be the event in spin space
that \(q(\nu_\sigma)\) exists and is less than \(b_\beta\).
It is tail measurable by the cylinder limits in Lemma~\ref{lem:tail}.
The event translates equivariantly up to null sets, by cofinality and
the vanishing relative size of the symmetric difference of a cube and
a fixed translate.

For the positive finite tilt \(U\) of \eqref{eq:update}, conditional
Bayes' formula gives the transformed components
\[
 \nu'_\sigma(f)=\frac{\nu_\sigma(U f)}{\nu_\sigma(U)}
 \quad\text{for almost every }\sigma .
\]
This holds under both spin measures by equivalence. The distribution
on the old tail is reweighted by the strictly positive factor
\(\nu_\sigma(U)/\Gamma(U)\). Lemma~\ref{lem:tiltq} shows that the event
\(D'\) for the updated environment and law agrees with \(D\) up to
null sets. In particular the event \(E=\{\Gamma(D)>0\}\) in the space
of triples is preserved in the resampling coupling.

We use the two levels of restriction in Newman and
Stein~\cite[\S7, Construction~1, pp.~11--12, and Theorem~7.1]{NS}.
They restrict using an edge-overlap interval relative to a reference
state and renormalize both within the surviving measures and across
them. Here the test is a threshold on the component's own spin
self-overlap, chosen so that the restricted selection would violate
\eqref{eq:meanq}.

Suppose \(\Prob(E)>0\). First condition the joint law of the triples
on \(E\). Stationarity persists. In the update coupling the fresh
variables are independent of the old triple and hence of \(E\).
Since that event is unchanged by the update, the conditioned law
retains resampling covariance. Its environment marginal also stays
unchanged. Indeed, the conditional probability of \(E\) given \((S,X)\)
is shift invariant almost surely, and the environment is ergodic.
To see the latter directly, take a bounded site function times a centered
bounded cylinder function of the multipliers. The cube averages tend
to zero in \(L^2\), since the translates of the finite bond list are
disjoint for all but finitely many relative shifts and the two processes
are independent. For a constant multiplier function use site ergodicity,
then use density of finite sums of products. Thus the conditional
probability is the constant \(\Prob(E)\).

Second, replace each \(\Gamma\) under this conditioned law by
\(\widehat\Gamma=\Gamma(\,\cdot\mid D)\). This is a measurable operation
by the cylinder construction. Conditioning on a tail event preserves
the Gibbs equations and the conditional laws given the tail on \(D\).
The operation commutes almost surely with translations and with
\eqref{eq:update}, since \(D'=D\) up to null sets and
\[
 \Gamma'(f\mid D')=\frac{\Gamma(\1_D U f)}{\Gamma(\1_D U)}
 =\frac{\widehat\Gamma(U f)}{\widehat\Gamma(U)} .
\]
We have obtained another stationary resampling-covariant selection with
the same environment marginal. Its sampled components satisfy \(q<b_\beta\)
almost surely, contradicting \eqref{eq:meanq} for this selection.
This proves \eqref{eq:q} with full component mass.

For the overlap, draw two independent replicas from the sampled \(\nu\).
Their enlarged joint law is stationary. Apply the ergodic theorem to
\(\sigma_x\tau_x\) and divide by the density to obtain almost sure
convergence in \eqref{eq:samerep}. At fixed environment and component
the limit is measurable on the tail of the pair, because discarding
any finite set leaves the limit unchanged. This tail is trivial under
\(\nu\otimes\nu\). In fact, the conditional expectation of a product of
two cylinder functions, one per replica, given their two exteriors
factors into the corresponding conditional expectations. Each converges
in \(L^2\) to a constant by purity, and sums of such products are dense.
The limit is thus constant within the product law. Integrating the
averages and using bounded convergence identifies it with \(q(\nu)\).

Finally, positive \(q(\nu)\) implies at least one nonzero one-spin mean.
Global reversal preserves the specification and extremality and gives a
different measure with the same squared means. An extremal \(\Gamma\)
coincides with its tail conditional measure almost surely, ruling out a
flip-invariant extremal \(\Gamma\) under the stated selection. Taking the
stationary selection from Proposition~\ref{prop:compact} and disintegrating
the full-probability conclusions over the environment gives the asserted
existence in almost every environment.
\end{proof}

\section{The scale of the two-point function}\label{sec:point}

The high-temperature expansion of Fr\"ohlich and Zegarlinski
\cite[Theorems~1--2]{FZ} gives squared-correlation bounds at the
power of the bond variance under their assumptions. For symmetric
bond laws Xu~\cite{Xu} reports a self-avoiding path bound with edge
weight \(\E\tanh^2(\beta J_e)\). For these laws such a bound also gives the upper scale below, by marking a longest step along each path. For susceptibility, see the Gaussian estimates of Chan~\cite[(21)]{chan} and Franz~\cite[Proposition~5]{Franz} and the symmetric-bond bound of Lebedev~\cite[Theorem~1.1]{Leb}. We use
Proposition~\ref{prop:forest} to isolate the direct bond uniformly in
distance, including when the multiplier has infinite variance. Recall
\(G_\beta,H_\beta\) from \eqref{eq:GH}.

\begin{theorem}\label{th:point}
For all sufficiently small \(\beta>0\), every deterministic \(S\), and
distinct \(x,y\in S\) at distance \(r\),
\begin{equation}\label{eq:bounds}
 c H_\beta(r)\le \E\,\mu(\sigma_x\sigma_y)^2\le C G_\beta(r)
\end{equation}
for the free law on any finite set containing \(x,y\) and for the free
limit. If \(X\) is symmetric or has finite variance, the upper bound
holds with \(H_\beta\) in place of \(G_\beta\). For finite variance,
\begin{equation}\label{eq:eqv}
 \E\,\mu(\sigma_x\sigma_y)^2
 =(1+o(1))\,\beta^2 r^{-2s}\E X^2
 \qquad(\beta\downarrow0).
\end{equation}
The constants and the error are uniform over the sites, occupied sets
and volumes.
\end{theorem}

\begin{proof}
Work first in finite volume. In general \(w_{xy}\le C_1 G_\beta(r)\).
For symmetric \(X\) the first term in \(w_{xy}\) vanishes and
\(w_{xy}\le H_\beta(r)\). For finite variance, with \(t=\beta r^{-s}\),
\[
 G_\beta(r)\le t^2\E X^2,\qquad
 \frac{H_\beta(r)}{t^2}=\E\min\{X^2,t^{-2}\}
 \longrightarrow \E X^2
\]
uniformly for \(0<t\le\beta\) as \(\beta\downarrow0\). Thus write
\(w_{xy}\le C_0 a(r)\), taking \(a=H_\beta\) in the latter two cases
and \(a=G_\beta\) otherwise. Each function is nonincreasing in \(r\)
and satisfies \(a(r/m)\le m^{2s}a(r)\) for \(m\ge1\).

\paragraph{A long edge.}
Apply the prediction estimate \eqref{eq:forest} with \(A=\{x\}\) and
\(B=\{y\}\). In a tree with \(m\) edges mark the vertex at \(y\).
Ordering the children gives at most \(m4^m\) marked shapes. At least
one edge of the path from the root to the mark has length at least
\(r/m\). For each of at most \(m\) choices of this edge bound its weight
by \(C_0 m^{2s} a(r)\). Cutting it leaves two trees rooted at the fixed
sites \(x\) and \(y\), reorienting the second tree as necessary. Summing
the remaining weights from the leaves, without injectivity constraints,
costs at most \(\lambda^{m-1}\). Thus the \(m\)-edge contribution is
at most
\[
 4(4C)^m C_0 m^{2s+2}a(r)\lambda^{m-1}.
\]
Here \(\lambda\) can be taken on the full lattice. Summing proves the
upper bound by \eqref{eq:lambda}. The terms \(m\ge2\) contribute
\(O(\lambda a(r))\). In particular, if \(m_0\) is the correlation after
deleting \(xy\), the same proof on the graph without that edge gives
\begin{equation}\label{eq:mzero}
 \E m_0^2\le C'\lambda a(r).
\end{equation}

\paragraph{Restoring the direct bond.}
Given the other couplings let \(H=\atanh m_0\), finite by positivity
of all finite free weights. The correlation is
\(\tanh(H+tX_{xy})\). For an independent copy \(X'\) of \(X\),
\[
 4\E_X\tanh^2(H+tX)\ge \E_{X,X'}\tanh^2(t(X-X')) .
\]
Indeed \(|\tanh(u-v)|\le|\tanh u|+|\tanh v|\), by monotonicity for
like signs and the addition formula for unlike signs. Fix \(M>0\)
with \(\Prob(|X'|\le M)>0\). On \(|X|>2M,\ |X'|\le M\), the difference
has magnitude at least \(|X|/2\), so the right side controls a positive
constant times the contribution to \(H_\beta(r)\) from \(|X|>2M\).
On the event that \(X\) and \(X'\) fall in two separated bounded
intervals of positive mass, we get a lower bound \(c t^2\) for
\(0<t\le1\). This controls the remaining part, at most \(4M^2 t^2\).
Combining the two bounds proves the lower estimate.

Finally, writing \(u=\tanh(tX_{xy})\), the addition formula gives
\[
 |\tanh(H+tX_{xy})-u|
 =|m_0|\frac{1-u^2}{1+m_0u}\le 2|m_0|.
\]
In finite variance the \(L^2\) error is \(O(\sqrt{\lambda H_\beta(r)})\)
by \eqref{eq:mzero}. Dominated convergence gives
\[
 \sup_{0<t\le\beta}\left|\frac{\E\tanh^2(tX)}{t^2}-\E X^2\right|\longrightarrow0
 \qquad(\beta\downarrow0).
\] Since \(\lambda\to0\), the triangle inequality
in \(L^2\) proves \eqref{eq:eqv}. All the estimates pass to the free
limit by Proposition~\ref{prop:free}.
\end{proof}

\section{Pressure per lattice site}\label{sec:pressure}

For earlier thermodynamic limits of long-range random systems see Khanin and Sinai~\cite{KS} and van Enter and van Hemmen~\cite[Case~II]{vEvH}. Our estimate for the cost of one additional edge is related to that of Contucci and Starr~\cite[Corollaries~2.1 and~4.4]{Starr}. At \(p=d/s\) the sum of the incident \(p\)-moments may diverge. We sum a truncated bound instead, and use the high-temperature estimates to differentiate the limit.

Let \(Z_N\) be the free partition sum on \(W_N\), with \(Z_N=1\) for an
empty set. We normalize by \(v_N=|C_N|\) throughout this section.

\begin{theorem}\label{th:pressure}
For stationary ergodic sites of positive density, at every fixed
\(0\le\beta<\infty\),
\[
 v_N^{-1}\log Z_N\longrightarrow P(\beta)
 \quad\text{in }L^1
\]
for a deterministic function \(P\). On a sufficiently short interval
starting at zero, \(P\) is continuously differentiable, with the right
derivative at zero, and
\begin{equation}\label{eq:pressure}
 P'(\beta)=\frac12\sum_{z\in\Z^d\setminus\{0\}}
 \E\!\left[\1_{\{0,z\in S\}}J_{0z}\Gamma^{\free}(\sigma_0\sigma_z)\right].
\end{equation}
The expectation is taken before summation. If \(\E X^2<\infty\), then
\begin{equation}\label{eq:slope}
 \lim_{\beta\downarrow0}\frac{P'(\beta)}{\beta}
 =\frac{\E X^2}{2}\sum_{z\ne0}\Prob(0,z\in S)|z|^{-2s}.
\end{equation}
\end{theorem}

\begin{proof}
We first take the thermodynamic limit conditionally on the sites
and bound the fluctuations due to the multipliers. For the derivative,
centering will let us subtract a deleted correlation before summing.

\paragraph{Conditional mean.}
Condition on the sites and add one previously absent bond \(J_e\).
For the deleted spin law \(\mu_0\) the change in log partition sum is
\(\phi(\beta J_e)\), where
\[
 \phi(u)=\log\mu_0(e^{u g_e}),\quad
 \phi(0)=0,\quad |\phi'|\le1,\quad 0\le\phi''\le1 .
\]
Thus \(0\le\phi(u)-u\phi'(0)\le 2\min\{u^2,|u|\}\). Averaging the
added bond kills the linear term. Omitting all bonds of length greater
than \(R\) changes \(v_N^{-1}\E[\log Z_N\mid S]\) by at most
\(C\sum_{|z|>R}G_\beta(|z|)\), uniformly in \(N,S\). This tends to zero
by \eqref{eq:shell}.

Fix \(R\). Tile the lattice by cubes of integer side \(L>2R\) and keep
the whole tiles contained in \(C_N\). Suppress bonds crossing tiles
and isolate the residual sites. The fraction of lattice sites within
range \(R\) of a tile face inside the whole tiles is \(O_d(R/L)\),
and the residual fraction is \(O_d(L/N)\) for \(N\ge L\). At fixed
range the sum of expected absolute incident bond strengths is uniformly
bounded. The conditional mean pressure changes by at most
\(C_{\beta,R}(1/L+L/N)\), using \(|\phi(u)|\le |u|\).
The isolated-site contribution is at most \(O_d(L/N)\log 2\).

Average over all \(L^d\) offsets of the tiling. Write \(B_L=\{0,\ldots,L-1\}^d\)
and let \(a_{L,R}(S)\) be the conditional mean log partition sum in
\(B_L\) at range \(R\). It is bounded for fixed \(L,R,\beta\), and the
averaged whole-tile contribution is exactly
\[
 \frac1{v_N L^d}
 \sum_{z:\ z+B_L\subset C_N} a_{L,R}(S-z).
\]
Each allowed origin occurs for one offset. The ergodic theorem for the
full translation group gives convergence in \(L^1\) at fixed \(L,R\)
to \(L^{-d}\E a_{L,R}(S)\). This avoids any assumption of ergodicity
under translations by multiples of \(L\). The error for the range-\(R\)
mean in the limit superior is \(O_{\beta,R}(1/L)\). Letting \(L\)
grow makes the conditional means Cauchy in \(L^1\) with a constant
limit, since they are approximated arbitrarily closely by constants.
Letting \(R\) grow does the same for the original conditional means.

\paragraph{Fluctuations.}
Still condition on \(S\), and expose the independent finite-volume bonds
one by one. Write \(\Delta_e\) for the resulting martingale differences
of \(\log Z_N\). Replacing one bond by an independent copy changes the
log partition sum by at most \(\beta|J_e-J'_e|\). Conditional Jensen
therefore gives \(\E[|\Delta_e|^p\mid S]\le C_p\beta^p\E|J_e|^p\).
For \(1<p<2\), the inequality
\[
 |u+v|^p\le |u|^p+p\,\operatorname{sgn}(u)|u|^{p-1}v+C_p|v|^p
\]
follows from H\"older continuity of the derivative of \(|u|^p\).
Iterate it for the martingale, whose linear terms have zero expectation.
Using \(sp=d\) gives
\[
 \E\left[\left|\log Z_N-\E[\log Z_N\mid S]\right|^p\mid S\right]
 \le C_p\beta^p\sum_{e\subset W_N}\E|J_e|^p
 \le C_\beta v_N\log(2+N).
\]
Dividing by \(v_N^p\) proves that the normalized fluctuations vanish
in \(L^p\), and hence in \(L^1\).

\paragraph{The derivative.}
Differentiate the finite expected pressure \(v_N^{-1}\E\log Z_N\),
permitted by the finite sum of integrable bond magnitudes. For each
occupied edge subtract under the expectation the independent correlation
\(m_0\) with that edge deleted. With the sites fixed and
\(m=\mu_{W_N}(g_e)\), this gives
\begin{equation}\label{eq:dom}
 |\E[J_e m\mid S]|
 =|\E[J_e(m-m_0)\mid S]|
 \le \E[|J_e|\min\{\beta |J_e|,2\}].
\end{equation}
Here \(m=\tanh(\atanh m_0+\beta J_e)\). The last bound is summable over
displacements uniformly on every bounded interval \(0\le\beta\le B\),
\(B>0\), by comparison with \(2G_B(r)/B\). It controls the series
of averaged contributions without requiring absolute summability
for a sampled environment.

Write the sum over unordered pairs as one half of the sum over origins
and nonzero displacements. Fix \(z\ne0\). Except for a vanishing fraction
of origins \(x\in C_N\), the translated cube \(C_N-x\) contains
\(C_{\lfloor\sqrt N\rfloor}\) and hence eventually \(0,z\). By
stationarity we may translate the expected contribution to the pair
\(0,z\) in that cube. Proposition~\ref{prop:free} compares every such
volume with the free limit conditionally on \(S\). The forest majorant
for leaving \(C_{\lfloor\sqrt N\rfloor}\) on the full lattice tends
to zero uniformly over these origins and
\(\beta\in[0,\beta_{\rm h}]\). Truncating \(|J_{0z}|\) at a fixed level
first, then removing the truncation by integrability, gives convergence
of the expected contribution to the summand in \eqref{eq:pressure}.
The boundary origins are negligible by \eqref{eq:dom}.

For fixed \(z\) the same comparison and truncation show that the limiting
expected contribution is a uniform limit of continuous finite-volume
functions of \(\beta\) on this interval. The summable bound
\eqref{eq:dom} passes to the limit and gives continuity of the sum.
We have proved convergence of the derivatives of the expected pressures
to a continuous function. Integrate from zero using \eqref{eq:dom}
and the already proved pressure convergence, with \(P(0)=\rho\log 2\).
This proves \eqref{eq:pressure}.

\paragraph{Finite variance.}
Divide the deleted difference in \eqref{eq:dom} by \(\beta>0\).
Writing \(H=\atanh m_0\) gives the identity
\[
 \frac{J_e(m-m_0)}{\beta}
 =J_e^2\int_0^1\sech^2(H+u\beta J_e)\,du .
\]
For fixed displacement \eqref{eq:mzero} implies \(H\to0\) in probability
uniformly over finite occupied volumes containing the pair.
The integral tends to one in probability and is bounded by one.
Truncate \(J_e^2\) and use integrability to obtain convergence of the
conditional expectations to \(\E J_e^2\) uniformly over such volumes.
This estimate survives the free limit, and \(\E J_e^2\) is summable
over displacements. Averaging over the occupations and summing proves
\eqref{eq:slope}.
\end{proof}

\section*{AI assistance}
AI tools contributed to the proof development, literature searches, informal mathematical checks and drafting of this manuscript. The independent checks of the arguments were performed by AI agents. They do not constitute peer review or formal verification.

\end{document}